\documentclass[11pt]{article}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Arbitrarily many equal harmonic gradients in simple three-connected disk maps}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit family answering Nie's Conjecture 2 on equal harmonic gradients in three-connected disk maps. For each integer $k\ge1$ a simple disk map with triangular boundary $ABC$, $3k+9$ vertices and $5k+20$ edges contains an oriented path $A=M_0,M_1,\ldots,M_k$. For every real vertex function harmonic at all interior vertices, the successive signed differences along this path are all
\[
 \frac{h(B)+h(C)-2h(A)}{2(k+1)}.
\]
The common boundary functional is nonzero, though it vanishes for some boundary assignments. Choosing $k=2m$ supplies $m$ pairwise vertex-disjoint equal-gradient edges with all endpoints interior. The argument uses reflection and a six-vertex terminal path that balances the last row. It applies to all positive integer parameters, without computational enumeration.
\end{abstract}
\section{Question and statement}
Xin Nie~\cite[Section 5, Conjecture 2, p.~19]{nie} asks whether for every positive integer $m$ there exists a three-connected disk map and $m$ distinct oriented edges whose gradients agree simultaneously for every function harmonic at all interior vertices. A disk map here is a finite cellular decomposition of a closed disk, with an underlying graph of girth at least three that stays connected after deletion of any set of at most two vertices. Harmonicity is the unweighted neighbor average; a gradient on $u\to v$ means $h(v)-h(u)$. The boundary data are arbitrary and the edges are chosen before the function. Nie's Figure 4.1(C) already gives triples of equal gradients. We give an explicit unbounded family, with distinct underlying edges and no multiplicity from parallel edges.
 
\begin{theorem}
For every integer $k\ge1$ there exists a simple three-connected disk map with boundary $ABC$, $3k+9$ vertices, $5k+20$ edges, and a central path $A=M_0,M_1,\ldots,M_k$ satisfying, for all harmonic interior extensions $h$ of arbitrary real boundary data,
\[
 h(M_i)-h(M_{i-1})
 =\frac{h(B)+h(C)-2h(A)}{2(k+1)},\qquad 1\le i\le k.
\]
The common linear functional of the boundary data is nonzero. In particular, Nie's Conjecture 2 holds. For each $m\ge1$ a choice of $k=2m$ yields $m$ equal-gradient edges with pairwise distinct interior endpoints.
\end{theorem}
\section{Construction and embedding}
Include the boundary triangle $ABC$. Make $k$ rows, each a path $L_i-M_i-R_i$. Join $A$ to all three vertices in row 1. Between consecutive rows connect matching columns. Add a six-vertex terminal path $W_1-W_2-W_3-W_4-W_5-W_6$. Join $L_k$ to $W_1,W_2$, $M_k$ to $W_3,W_4$, and $R_k$ to $W_5,W_6$. Connect $B$ to $W_1,W_2,W_3$ and $C$ to $W_4,W_5,W_6$. There are no other edges, and all labels are distinct except for $M_0=A$.
 
For a straight-line embedding, set $t=k+2$ and put $A=(0,t)$, $B=(-3t,0)$, $C=(3t,0)$. Row $i$ has height $t-i$ and abscissas $-1,0,1$ in that order. Put $W_j=(2j-7,1)$. Every nonboundary vertex is strictly inside the triangle: the horizontal half-width is $3i$ at row $i$, and $3(k+1)>5$ at height one. By convexity, edges joining such points remain inside except at boundary endpoints. The two long outer sides cannot intersect them. In every band between neighboring levels the connecting segments have weakly ordered endpoints at both ends, with strict separation at at least one end for distinct segments. At an intermediate height the abscissa difference is a convex combination of those separations with strictly positive weights, so segments cannot cross or overlap. Horizontal edges connect consecutive vertices. No edge passes through an unrelated vertex, and the listed incidences introduce neither loops nor repeated edges.
 
The face descriptions below make the cellular decomposition explicit. The two side chains close off the regions outside the central bands, using the corresponding boundary side edges. All cycles are simple and enclose polygonal disks, including the case $k=1$ with no intervening rows. At $k=1$ some consecutive side edges are collinear, but no unrelated vertex lies on an edge. Strict convexity of individual faces is not required by the question.
\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.71\linewidth}r}
\toprule
Bounded regions & Count\\\midrule
Top: $AL_1M_1$ and $AM_1R_1$ & 2\\
Between rows: one quadrilateral per adjacent column pair & $2(k-1)$\\
Above $W$: three triangles on the pairs and two quadrilaterals across gaps & 5\\
Below $W$: two triangles at $B$, two at $C$, one $BW_3W_4C$ & 5\\
Side faces: $AL_1\cdots L_kW_1B$ and $AR_1\cdots R_kW_6C$ & 2\\\bottomrule
\end{tabular}
\end{center}
Each boundary edge occurs once in these cycles and each interior edge twice. The regions meet in shared whole edges or vertices when they meet. The outside face has boundary $ABC$. The vertex and edge counts are
\begin{align*}
 |V|&=3+3k+6=3k+9,\\
 |E|&=3+2k+3+3(k-1)+5+6+6=5k+20.
\end{align*}
There are $2k+12$ bounded faces, consistent with the disk Euler identity $|V|-|E|+F=1$.
 
\section{Three-connectivity}
Every interior vertex has three paths to the distinct vertices $A,B,C$, meeting only at their start and having no intermediate boundary vertices. From a row vertex, go up its own column to $A$. The paths to $B$ and $C$ go in opposite directions along its row to the left and right columns, then down these columns to $L_k$ and $R_k$, continuing via $W_1$ to $B$ and via $W_6$ to $C$. A horizontal or downward portion may be empty; at an outer-column start the routes going upwards and downwards lie on opposite parts of that column. From $W_j$, go left on the terminal path to $W_1$ and $B$, right on it to $W_6$ and $C$, and through its unique last-row neighbor up that column to $A$. Again at an end one horizontal portion is empty.
 
After deleting at most two vertices, the surviving boundary vertices form a nonempty connected graph because $ABC$ is a triangle. For every surviving interior vertex at most two of the three disjoint paths are spoiled, even if boundary endpoints are deleted. Its remaining path connects it to the surviving boundary. Thus every surviving vertex lies in the same component. The underlying graph is three-connected in the stipulated sense, simple, with girth exactly three. Together with the embedding this establishes the required disk map.
 
\section{Harmonicity and arbitrary boundary data}
For any real boundary values the interior solution is unique. Indeed the difference of two solutions with zero boundary cannot have a positive maximum inside: by the average rule all its neighbors would attain that maximum, propagating along a path to the boundary. Applying this to its negative gives a trivial homogeneous kernel. The square linear system is therefore invertible, proving existence as well as uniqueness for arbitrary boundary data.
 
Let $\sigma$ be reflection across the middle column, a graph automorphism fixing $A$ and every $M_i$, interchanging $L_i$ with $R_i$, $W_j$ with $W_{7-j}$ and $B$ with $C$. It preserves each interior unweighted neighbor equation. Hence $g=(h+h\circ\sigma)/2$ is harmonic in the interior and has boundary values
\[
 a=h(A),\qquad b=(h(B)+h(C))/2
\]
at $A$ and jointly at $B,C$ respectively. Crucially $g$ agrees with $h$ on the middle column including $A$; the original function need not itself be reflection-symmetric.
 
Set $d=(b-a)/(k+1)$. Consider the function with these averaged boundary data, constant $a+id$ on row $i$, and constant $b-d/2$ on the terminal path $W$. Horizontal edges contribute zero to each sum of neighbor differences. For every earlier row, the upward and downward differences are $-d,d$. In the final row the upward difference is $-d$ and the two downward differences are $d/2$ each, including the case of a single row $k=1$. At every $W$ vertex the difference to its last-row neighbor is $-d/2$, and that to its boundary neighbor is $d/2$. These differences sum to zero at every interior vertex. By Dirichlet uniqueness this test function equals $g$.
 
Consequently $h(M_i)=a+id$, including $M_0=A$, and each successive signed difference equals $d$. Equivalently the central value in boundary order $A,B,C$ is
\[
 h(M_i)=\left(1-\frac{i}{k+1}\right)h(A)
       +\frac{i}{2(k+1)}(h(B)+h(C)).
\]
This gives the announced gradient. The functional is nonzero, since boundary data $(1,0,0)$ give the common value $-1/(k+1)$, but it vanishes on the plane $2h(A)=h(B)+h(C)$. A requirement of nonvanishing for every assignment would not even allow constant boundary assignments and is not the source question.
 
With $k=m$ the $m$ consecutive arrows $M_{i-1}\to M_i$ are distinct as underlying edges. The first has boundary endpoint $A$, allowed in the question. With $k=2m$ choose the $m$ arrows $M_{2j-1}\to M_{2j}$, $j=1,\ldots,m$; their $2m$ endpoints are distinct interior vertices. This proves the theorem for all positive integers. The drawing was used solely to specify the disk map; its Euclidean lengths need not represent harmonic gradients.
 
\section{Independent absorption argument}
The separate automated review also reconstructed the central coefficient formula by stopping simple random walk on first hitting $ABC$. From any interior vertex, absorption is almost sure: in this finite connected graph bounded-length paths to the boundary give a fixed positive chance to be absorbed in each sufficiently long block. Expected boundary payoff is harmonic by first-step conditioning and agrees with the boundary data.
 
Ignoring horizontal steps until the next level change, the conditional probabilities of the next level change being up and down are $1/2,1/2$ before the final row, $1/3,2/3$ at the final row and $1/2,1/2$ on $W$, regardless of the horizontal position. Thus these conditional probabilities persist after any finite sequence of horizontal steps; the next level change occurs almost surely. For hitting $A$ combine $B,C$ into an absorbing level. If $p_i$ is the probability of hitting $A$ from row $i$ and $p_W$ from $W$, the level process gives
\[
 p_0=1,\quad 2p_i=p_{i-1}+p_{i+1}\ (i<k),\quad
 3p_k=p_{k-1}+2p_W,\quad 2p_W=p_k .
\]
Taking $p_{k+1}=0$ fictitiously, the final-row identity reduces to $2p_k=p_{k-1}$. Hence $p_i=1-i/(k+1)$, including $k=1$. Reflection makes the other two absorption probabilities from $M_i$ equal, each $i/(2(k+1))$. Their linear combination against arbitrary boundary values is the same central formula above. This independent derivation does not rely on solving the potentials away from the middle column.
\section{Attribution and release scope}
Parallel wires and pole-free two-wire attachments can force repetitions in electrical networks~\cite{bsst,tutte}; simplicity and three-connectivity exclude both here. Equality for a single excitation is weaker than equality of signed boundary functionals. Reflection, uniqueness and random-walk representation are established tools. This construction answers Nie's Conjecture 2, not Conjecture 1, Question 2 or the squared-rectangle enumeration consequence. The central vertices are distinguished by $A$-only data, consistently with Nie's nearby distinct-vertex proposition.

The proof requires no census, data or software certificate. Five separately checked Lean 4.37.0-rc1 algebra lemmas cover row recurrence, affine profile, terminal balance and scaled gradients, not the graph or harmonicity proof. I designed the AI orchestration, including the instructions and verification steps used throughout the research. AI assistance contributed to mathematical exploration, proofs, exact computations and separate model-based review. The main theorem is not fully formalized; independent human peer review has not occurred.

\end{document}